\documentclass{amsart}
\usepackage{amsfonts}
\usepackage{amsmath,amssymb}
\usepackage{amsthm}
\usepackage{amscd}
\usepackage{graphics}
\usepackage{graphicx}

\theoremstyle{remark}{
\newtheorem{Def}{{\rm Definition}}

\newtheorem{Rem}{{\rm Remark}}

}
\theoremstyle{plain}
{
\newtheorem{Cor}{Corollary}
\newtheorem{Prop}{Proposition}
\newtheorem{Thm}{Theorem}
\newtheorem*{MainThm}{Main Theorem}

}

\begin{document}
\title[Characteristic Morse-Bott functions of simple fold maps]{Morse-Bott functions associated to simple fold maps}
\author{Naoki kitazawa}

\address{Osaka Central Advanced Mathematical Institute (OCAMI) \\
3-3-138 Sugimoto, Sumiyoshi-ku Osaka 558-8585
TEL: +81-6-6605-3103
}
\email{naokikitazawa.formath@gmail.com}
\urladdr{https://naokikitazawa.github.io/NaokiKitazawa.html}
\maketitle
\begin{abstract}
Morse(-Bott) functions have been fundamental and strong tools in geometry and important objects in singularity theory of differentiable maps and related geometry. {\it Fold} maps are higher dimensional generalizations of Morse functions, formulated and first studied in the 1950s by Thom and Whitney. We study Morse-Bott functions naturally associated to certain fold maps.

Since the 1990s, mainly by Saeki, subclasses of fold maps such as {\it special generic} maps and {\it simple} fold maps have been studied. The canonical projections of the unit spheres are generalized to them. The author has studied {\it round} fold maps since the 2010s, including its formulation. They are fold maps whose singular value sets are disjoint spheres embedded concentrically and this is another generalization. He has introduced Morse-Bott functions associated to round fold maps and studied construction on certain $3$-dimensional manifolds and classifications for certain cases, recently. We generalize this.

\end{abstract}
\section{Introduction.}
\label{sec:1}

Morse(-Bott) function theory has been fundamental and strong in geometry. In singularity theory of differentiable maps and related geometry, these functions are important objects to study.
Morse functions have been generalized to higher dimensional situations and {\it fold} maps are formulated and studied by Thom and Whitney first in the 1950s (\cite{thom, whitney}). A fold map is a smooth map which is locally a submersion or the product map of a Morse function and the identity map on a suitable smooth manifold. 

For Morse functions, refer to \cite{milnor1, milnor2}, and \cite{banyagahurtubise}, for Morse-Bott functions. Introduction to singularity theory of differentiable maps is systematically explained in the textbook \cite{golubitskyguillemin}. We also refer to the paper \cite{kitazawa6} of the author for several fundamental terminologies and notions.

For a differentiable map $c:X \rightarrow Y$, the {\it singular set} $s(c)$ is the set of all singular points of $c$ and $c(S(c))$ is the {\it singular value set} of it. We use "critical" instead of "singular" in the case $Y:=\mathbb{R}$, the case of a real valued function, and the case $Y$ being (at most) $1$-dimensional.

In the present paper, we study fold maps naturally associated to fold maps of certain classes, {\it simple} fold maps. The class contains elementary fold maps such as the canonical projections of the unit spheres and as a general class, fold maps whose restrictions to the singular sets are embeddings, including round fold maps, whose singular values sets are concentric spheres. We respect functions first discussed in \cite{kitazawa10} by the author, as a {\it characteristic function} of a round fold map, defined as the composition of the round fold map with the natural height of a natural disk containing the image of the fold map.

In the next section, we review history of fold maps and related global singularity theory and studies on the characteristic functions of round fold maps and introduce our main result, Main Theorem. In the third section, we present additional arguments on fold maps and Reeb spaces of smooth functions. We discuss Main Theorem (\ref{mthm:1.1}) in the fourth section. In the fifth section, we discuss Main Theorem (\ref{mthm:1.2}). The sixth section is for our further examples with remark and Theorems \ref{thm:8} and \ref{thm:12} are our additional result.
\section{Fold maps, global singularity theory and our main result.}
\label{sec:2}
\subsection{Global singularity theory and several classes of fold maps.}
In so-called global singualrity theory and related differential topology, global geometric properties of fold maps, especially, differential topological ones, have been studied. \cite{fukuda, saeki1, saeki2} are of related pioneering studies.

A {\it fold} map $f:M \rightarrow N$ between manifolds with no boundary is a smooth map defined for $\dim M \geq \dim N \geq 1$ and defined as a Morse function or a smooth map into $1$-dimensional manifold $N$ which is locally Morse for suitable local coordinates, or a map locally represented as a submersion or the product of a Morse function and the identity map on some open set in the ($\dim N-1$)-dimensional Euclidean space ${\mathbb{R}}^{\dim N-1}$ for $\dim N \geq 2$ and suitable local coordinates. The singular set $S(f)$ is an ($\dim N-1$)-dimensional regular smooth submanifold of $M$ and with no boundary and the restriction $f {\mid}_{S(f)}$ is an immersion.

Simplest is the canonical projection of the unit sphere $S^k:=\{x=(x_1,\ldots x_{k+1}) \in {\mathbb{R}}^{k+1} \mid {\Sigma}_{j=1}^{k+1} {x_j}^2=1\}$ to ${\mathbb{R}}^{k_1}$ ($k \geq k_1$). 
Related to this, we introduce ${\pi}_{k,k_1}:{\mathbb{R}}^k \rightarrow {\mathbb{R}}^{k_1}$ ($k>k_1 \geq 1$), the projection to the 1st $k_1$ components. The canonical projection above is ${\pi}_{k,k_1} {\mid}_{S^k}$. Its image is the $k_1$-dimensional unit disk $D^{k_1}:=\{x=(x_1,\ldots x_{k_1}) \in {\mathbb{R}}^{k_1} \mid {\Sigma}_{j=1}^{k_1} {x_j}^2 \leq 1\}$. 
$S({\pi}_{k,k_1} {\mid}_{S^k})$ is the equator $\{x=(x_1,\ldots x_{k_1},0,\ldots) \in {\mathbb{R}}^{k+1} \mid {\Sigma}_{j=1}^{k} {x_j}^2=1\}$.

We explain classes of fold maps generalizing ${\pi}_{k,k_1} {\mid}_{S^k}$. 
A {\it special generic} map $f:M \rightarrow N$ is a smooth map which is at each singular point represented as the product of the height function $h_{D^{\dim M-\dim N+1}}:D^{\dim M-\dim N+1} \rightarrow \mathbb{R}$ ($h_{D^{\dim M-\dim N+1}}(x):={\Sigma}_{j=1}^{\dim M-\dim N+1} {x_j}^2$: $x=(x_1,\ldots x_{\dim M-\dim N+1})$) and the identity map on an open set in ${\mathbb{R}}^{\dim N-1}$ for suitable local coordinates. This is a fold map. Special generc maps are actively studied mainly by Saeki since the 1990s.
A related pioneering paper is \cite{saeki2}, and they have already appeared in \cite{burletderham, furuyaporto}. It has been shown that the differentiable structures of (homotopy) spheres of their domains are strongly restricted. As a kind of elementary exercises on related singularity theory and differential topology, on a manifold represented as a connected sum ${\sharp}_{i=1}^{l_0} (S^{k_i} \times S^{m-k_i})$ of $l_0 \geq 0$ products $S^{k_i} \times S^{m-k_i}$  ($1 \leq k_i \leq n-1$), taken in the smooth category, we have a special generic map into ${\mathbb{R}}^n$ as follows ($m \geq n\geq 2$).
\begin{itemize}
\item The image is represented as a boundary sum ${\sharp}_{i=1}^{l_0} (S^{k_i} \times D^{n-k_i})$, taken in the smooth category.
\item The restriction to its singular set is an embedding.
\end{itemize}
We define {\it simple} fold maps. For this, we define the Reeb space $R_c$ of a continuous map $c:X \rightarrow Y$. We have a natural equivalence relation ${\sim}_c$ on $X$ by the following rule. $x_1 {\sim}_c x_2$ if and only if they are in a same connected component of a same preimage $c^{-1}(y)$ and $R_c:=X/{\sim c}$. We also have the quotient map $q_c:X \rightarrow R_c$ and the unique continuous map $\bar{c}:R_c \rightarrow Y$  with $c=\bar{c} \circ q_c$.
\begin{Def}
A fold map $f:M \rightarrow N$ is {\it simple} if $q_f:S(f) \rightarrow R_f$ is an embedding. 
\end{Def}
Special generic maps are simple fold maps. A fold map $f$ such that $f {\mid}_{S(f)}$ is an embedding is an {\it image simple} fold map. This is first named in \cite{sadykovsaeki} recently, where this class has been important since studies such as \cite{saeki3, saeki4}. {\it Round} fold maps are specific image simple fold maps.
\begin{Def}
Two smooth map $c_1:X_1 \rightarrow Y_1$ and $c_2:X_2 \rightarrow Y_2$ are $\mathcal{A}$-equivalent if there exist a pair of diffeomorphisms $({\phi}_X:X_1 \rightarrow X_2,{\phi}_Y:Y_1 \rightarrow Y_2)$ satisfying ${\phi}_Y \circ c_1=c_2 \circ {\phi}_X$. In the case $Y_1=Y_2$ and ${\phi}_Y$ is the identity map, "$\mathcal{A}$" is replaced by "$\mathcal{R}$".
\end{Def}
Hereafter, we use $tA:=\{(tx_1,\ldots tx_{k}) \mid x=(x_1,\ldots x_k) \in A\}$ for $A \subset {\mathbb{R}}^k$ and $t \in \mathbb{R}={\mathbb{R}}^1$.
\begin{Def}
 A {\it round} fold map $f:M \rightarrow N={\mathbb{R}}^n$ ($n \geq 2$)  is a fold map on a closed and connected manifold $M$ whose restriction to the singular set is an embedding and  which is $\mathcal{A}$-equivalent to a fold map whose singular value set is of the form ${\sqcup}_{i=1}^l (iS^{n-1}) \subset {\mathbb{R}}^n$ with $l>0$. 

A round fold map $f$ with $f(S(f))$ being of the following form is said to be a {\rm (}{\it completely}{\rm )} {\it normalized} round fold map or a {\it CNRF} {\rm (}{\it NRF}{\rm )} map.

\end{Def} 
\begin{Thm}[\cite{kitazawasaeki1}]
\label{thm:1}
For a CNRF $f:M \rightarrow {\mathbb{R}}^n$, we have its {\it page Morse function} as the composition of $f {\mid}_{f^{-1}(\{tx_0 \mid t \geq \frac{1}{2}\})}$ with the map mapping $tx_0$ to $t$ uniquely, up to $\mathcal{R}$-equivalence, independent of $x_0$.  
\end{Thm}
\subsection{Characteristic Morse-Bott functions of round fold maps.}
We review \cite{kitazawa8}, where we do not assume our non-trivial arguments with result, there.
We consider a CNRF map $f:M \rightarrow {\mathbb{R}}^n$ of the form $f(S(f))={\sqcup}_{i=1}^l (r_iS^{n-1}) \subset {\mathbb{R}}^n$. We restrict the space of the target to $(l+\frac{1}{2})D^{\dim N}-(l+\frac{1}{2})S^{\dim N-1}$ and compose the function $h_{(l+\frac{1}{2})D^{\dim N}-(l+\frac{1}{2})S^{\dim N-1}}(x)={\Sigma}_{j=1}^n {x_j}^2$ ($x:=(x_1,\ldots x_n)$). We have a function $f_{{\rm C},l}:M \rightarrow \mathbb{R}$.
\begin{Prop}[\cite{kitazawa8}]
\label{prop:1}
The function $f_{{\rm C},l}$ is a Morse-Bott function. This is a {\rm characteristic Morse-Bott function} of $f$.
\end{Prop}
We can define this notion for NRF maps.
\begin{Thm}[\cite{kitazawa8}]
\label{thm:2}
In the case where $M$ is $3$-dimensional and orientable, $f_{{\rm C},l}$ is a Morse-Bott function whose critical set is the disjoint union of finitely many circles $S^1$ and each of whose level sets containing no critical point is diffeomorphic to a disjoint union of finitely tori $S^1 \times S^1$.
\end{Thm}
For this, remember that such a $3$-dimensional manifold is characterized as a graph manifold in \cite{kitazawasaeki2}. It is also important that a graph manifold is a $3$-dimensional closed, connected, and orientable manifold which is obtained by gluing circle bundles over compact and connected surfaces along boundaries, diffeomorphic to tori. Such manifolds have been also characterized as $3$-dimensional closed, connected and orientable ones admitting simple fold maps into ${\mathbb{R}}^2$ and ones admitting image simple fold maps into ${\mathbb{R}}^2$ (\cite{saeki3}). 
\begin{Thm}[\cite{kitazawa8}]
\label{thm:3}
There exists a one-to-one correspondence among $\mathcal{R}$-equivalence classes of CNRF maps, those of their page Morse functions, and those of characterictic Morse-Bott functions of these round fold maps, in the case $m-n=1$ and $n \geq 4$.
\end{Thm}
\subsection{Our main result.}
Roughly, our main result is as follows.
\begin{MainThm}
\label{mthm:1}
\begin{enumerate}
\item \label{mthm:1.1} We can extend the notion of characteritic Morse-Bott function of a round fold map to that of an image simple fold map {\rm (}Theorem \ref{thm:6}{\rm )}.
\item \label{mthm:1.2} We can define the notion of characteritic Morse-Bott function of a simple fold map which may not be simple {\rm (}Theorem \ref{thm:7}{\rm )}.
\end{enumerate}
\end{MainThm}
We prove them in the fourth and the fifth sections.
\section{Additional arguments on fold maps and Reeb spaces of smooth functions.}
\label{sec:3}
\subsection{Additional arguments on fold maps.}
We review fundamental propositions on structures of special generic maps and simple fold maps.


Hereafter, for a subspace $Y \subset X$, its closure in $X$ is denoted by ${\overline{Y}}^X$.

Theorem \ref{thm:4} is for special generic maps. This is first presented by Saeki, in \cite{saeki2}.
\begin{Thm}[\cite{saeki2}]
\label{thm:4}
For a special generic map $f:M \rightarrow N$ on a closed manifold $M$ with $\dim M>\dim N \geq 1$, the following hold.
\begin{enumerate}
\item $R_f$ has the structure of a smooth manifold of dimension $\dim N$. $q_f:M \rightarrow R_f$ is regarded to be a surjection and $\bar{f}:R_f \rightarrow N$ is regarded to be an immersion. 

\item The restriction $q_f {\mid}_{{q_f}^{-1}(R_f-C(\partial R_f))}$ is the projection of a smooth bundle whose fiber is $S^{\dim M-\dim N}=\partial D^{\dim M-\dim N+1}$.
\end{enumerate}
\end{Thm}
We review a fundamental proposition for fold maps.
\begin{Prop}
\label{prop:2}
For a simple fold map $f:M \rightarrow N$ on a closed manifold $M$ with $\dim M \geq \dim N \geq 1$, each connected component $S_{\lambda}(f)$ of $S(f)$ consists of singular points $p_{\lambda}$, where $f$ is represented as the product of a Morse function $f_{p_{\lambda}}$ with exactly one critical point of a fixed index $i(p_{\lambda},f_{p_{\lambda}})$ and the identity map on an open subspace of ${\mathbb{R}}^{\dim M-\dim N+1}$. We can define the minimum between $i(p_{\lambda},f_{p_{\lambda}})$ and $\dim M-\dim N+1-i(p_{\lambda},f_{p_{\lambda}})$ uniquely and this is the {\rm absolute index $i_{{\rm a},p_{\lambda},f}$ of $p_{\lambda}$} and {\rm the index $i_{{\rm a},S_{\lambda}(f),f}$ of $S_{\lambda}(f)$} for the fold map $f$.
\end{Prop}

Note that the index $i(p,c)$ of a critical point $p$ for a Morse function $c:X \rightarrow \mathbb{R}$ is different from $i_{{\rm a},p_{\lambda},f}$.

\begin{Def}
A Morse function $c:X \rightarrow \mathbb{R}$ is {\it ordered} if for two distinct critical points $p_1$ and $p_2$ of $c$ with their indices $i(p_1,c)$ and $i(p_2,c)$ satisfying $i(p_1,c)<i(p_2,c)$, it holds that $c(p_1)<c(p_2)$. An ordered one is {\it strongly ordered} if in addition $c(p_1)=c(p_2)$ for any two distinct critical points $p_1$ and $p_2$ of $c$ satisfying $i(p_1,c)=i(p_2,c)$.   
\end{Def}

Theorem \ref{thm:5} is of fundamental propositions on structures for simple fold maps. See \cite{kobayashisaeki, saeki1} and see also \cite[Proposition 2]{kitazawa4}. 
\begin{Thm}
\label{thm:5}
For a simple fold map $f:M \rightarrow N$ on a closed manifold $M$ with $\dim M>\dim N \geq 1$, the following hold.
\begin{enumerate}
\item $R_f$ has the structure of a CW complex of dimension $\dim N$, $R_f-q_f(S(f))$ has the structure of a smooth manifold of dimension $\dim N$, and for each connected component $R_{o,f}$ of $R_f-q_f(S(f))$, ${\bar{f}} {\mid}_{\overline{R_{o,f}}^{R_f}}$ is an immersion.
\item There exists a small regular neighborhood $N(q_f(S(f)))$ of $q_f(S(f))$ in $R_f$ and each connected component $N_{\lambda}(f)$ of $N(q_f(S(f)))$ is a bundle over a connected component $C_{\lambda}(f)$ of $q_f(S(f))$, with ${\sqcup}_{\lambda \in {\Lambda}_{q_f}} C_{\lambda}(f)=q_f(S(f))$. For the connected component which is the image $C_{0,\lambda}(f)$ of a connected component $S_{0,\lambda}(f)$ of $S(f)$ of absolute index $0$, the fiber is diffeomorphic to $D^1${\rm :} we represent this fiber by the representation $\{0 \leq t \leq 1\}$ and the bundle is trivial, with the base space $C_{0,\lambda}(f)$ being realized as the image of the section corresponding to $0 \in \{0 \leq t \leq 1\}$.

Furthermore, in each of the other cases $C_{\lambda}(f)$, the fiber and the structure group are as either of the following.
\begin{itemize}
\item Its fiber is $D^1$ and its structure group is trivial.
\item Its fiber is $D^1$ and its structure group is of order $2$, where the non-trivial element is for the action mapping $t \in D^1$ to $-t \in D^1$.
\item Hereafter, $K:=\{re^{i\theta} \mid 0 \leq r \leq 1,\theta=0,\frac{2\pi}{3},\frac{4\pi}{3}\}$.
 Its fiber is $K$ and its structure group is trivial.
\item Its fiber is $K$ and its structure group is of order $2$, where the non-trivial element is for the action mapping $t \in K$ to the conjugate $\overline{t} \in K$.
\end{itemize}
Furthermore, for the bundles, the following hold.
\begin{itemize}
\item For each bundle, the base space is realized as the image of the section corresponding to $0 \in D^1,K$.
\item For each point $p_{\lambda} \in C_{\lambda}(f)$ and its small neighborhood $V_{p_{\lambda}} \subset C_{\lambda}(f)$ in $C_{\lambda}(f)$, the restriction of the bundle to $V_{p_{\lambda}}$ is mapped to a trivial smooth bundle $N(V_{p_{\lambda}})$ over $\bar{f}(V_{p_{\lambda}})$ whose fiber is diffeomorphic to $D^1$, by $\bar{f}:R_f \rightarrow {\mathbb{R}}^n$. Furthermore, $\bar{f}(V_{p_{\lambda}})$ is mapped to the image of the section $S_0(V_{p_{\lambda}})$ corresponding to $0 \in D^1,K$. 

\item Furthermore, in the situation above, for the fiber $K$, $\{r \mid 0 < r \leq 1\}$ is mapped into one connected component of $N(V_{p_{\lambda}})-S_0(V_{p_{\lambda}})$ and $K-\{r \mid 0 \leq r \leq 1\}$  is mapped into the remaining connected component of $N_j(V_{p_{\lambda}})-S_0(V_{p_{\lambda}})$. 

We can define the subbundle with fibers $\{r \mid 0 < r \leq 1\}$ for $C_{\lambda}(f)$, independent of the choice of $p_{\lambda} \in C_{\lambda}(f)$, $V_{p_{\lambda}} \subset C_{\lambda}(f)$ and $N(V_{p_{\lambda}})${\rm :} we call the subbundle $S_{C_{\lambda}(f)}$ a {\it stem} for $C_{\lambda}(f)$. We can define the subbundle $A_{C_{\lambda}(f)}$ with fibers $K-\{r \mid 0 \leq r \leq 1\}$ independent of the choice and we call this {\it arms} for $C_{\lambda}(f)$.
\end{itemize}
\item The composition of the restriction of $q_f$ to ${q_f}^{-1}(N(q_f(S(f))))$ with the canonical projection to $q_f(S(f))$ is the disjoint union of the projections of smooth bundles over $C_{\lambda}(f)$ whose fibers are some {\rm (}$\dim M-\dim N+1${\rm )}-dimensional compact and connected manifolds $F_{\lambda,f}$.
\item The restriction $q_f {\mid}_{{q_f}^{-1}(R_{o,f})}$ is regarded to be the projection of a smooth bundle over each connected component $R_{o,f}$ of $R_f-q_f(S(f))$ whose fiber is diffeomorphic to ${q_f}^{-1}(p_{o,f})$ {\rm (}$p_{o,f} \in R_{o,f}${\rm )} and a closed and connected manifold of dimension {\rm (}$\dim M-\dim N${\rm )}.
\end{enumerate}
\end{Thm}

\subsection{Reeb spaces and Reeb digraphs of Morse-Bott functions on compact manifolds.}

Given a Morse-Bott function $c:X \rightarrow \mathbb{R}$ on a compact manifold whose boundary $\partial X$ is the disjoint union ${\partial}_1 X \sqcup {\partial}_2 X$ of two closed sets ${\partial}_1 X$ and ${\partial}_2 X$ of $\partial X$ as follows.
\begin{itemize}
\item Each ${\partial}_i X$ is empty or a (${\dim X-1}$)-dimensional closed manifold.
\item If ${\partial}_1 X$ is not empty, then this is the level set $c^{-1}(c_{\min})$ of the minimum $c_{\min}$ of $c$.
\item If ${\partial}_2 X$ is not empty, then this is the level set $c^{-1}(c_{\max})$ of the maximum $c_{\max}$ of $c$.
\end{itemize} 

We call such a Morse-Bott function is said to be {\it compatible with the boundary} or {\it CWB}.

We can have a digraph $\overrightarrow{R_c}$ whose underlying space is $R_c$ as follows. This is the {\it Reeb digraph} of $c$.
\begin{itemize}
\item A point $v$ of $R_c$ is a vertex if and only if either the following hold: ${q_c}^{-1}(v)$ contains some critical point of $c$ or $\bar{c}(v)$ is equal to the extremum of $c$ ($c_{\max}$ or $c_{\min}$).
\item Each edge $e$ of $R_c$ is oriented as an edge from $v_{e,1}$ to $v_{e,2}$ if and only if $\bar{c}(v_{e,1})<\bar{c}(v_{e,2})$.
\end{itemize}
For such graph structures, see a pioneering paper \cite{reeb} and see \cite{izar, martinezalfaromezasarmientooliveira} for the Morse-Bott function case. For related general topological theory and combinatorial one, see \cite{saeki6}.

Digraphs are important in our present paper. We consider digraphs with the function like $\bar{c}:\overrightarrow{R_c} \rightarrow \mathbb{R}$. In other words. a digraph $\overrightarrow{G}$ means a pair of the underlying graph $G$ with oriented edges and a continuous function $c_G:G \rightarrow \mathbb{R}$ such that each edge $e$ is oriented and connecting two distinct vertices $v_{e,1}$ and $v_{e,2}$ and that each edge is oriented by the rule as presented in the exposition of the Reeb digraph $\overrightarrow{R_c}$.

Two digraphs are defined to be {\it isomorphic} if there exists a homeomorphism between them mapping the vertex set of a graph onto that of the other and preserving the orders for the values at vertices.

A {\it path digraph} $\overrightarrow{G_{\rm P}}$ means a digraph whose underlying space is $G_{\rm P}$ and homeomorphic to a one-point set or $D^1$ and which is equipped with a monotone function $c_{G_{\rm P}}:G_{\rm P} \rightarrow \mathbb{R}$ on $G_{\rm P}$.

We review and present a fundamental proposition on such a Morse function.

\begin{Prop} 
\label{prop:3}
For a CWB Morse function $c:X \rightarrow \mathbb{R}$ on a compact manifold is deformed to a strongly ordered Morse function $c_{\rm o}:X \rightarrow \mathbb{R}$ by a smooth homotopy $h_c:X \times \{t \mid 0 \leq t \leq 1\} \rightarrow \mathbb{R}$ with $c(x)=h_c(x,0)$ and $c_{\rm o}(x)=h_c(x,1)$ as follows.
\begin{enumerate}
\item In the homotopy, for each function $c_{h,t}:X \rightarrow \mathbb{R}$ defined by $c_{h,t}(x):=h_c(x,t)$, ${c_{h,t}}^{-1}(c_{\min})={\partial}_1 X$ and ${c_{h,t}}^{-1}(c_{\min})={\partial}_2 X$.
\item Each $c_{h,t}$ is a CWB Morse function for $0 \leq t \leq 1$.
\item The numbers of all crtical points of index $0 \leq i \leq \dim X$ for  the functions $c_{h,t}$ are constant for $0 \leq t \leq 1$. 
\end{enumerate}
\end{Prop}
Proposition \ref{prop:4} is also a related fundamental fact and a fundamental theorem on Morse functions on compact surfaces. This is also from theory of \cite{michalak1, michalak2}.

Let $\chi(X)$ be the Euler number of a topological space $X$ and for a Morse function $c:X \rightarrow \mathbb{R}$ on a compact manifold $X$, let $n_{i,c}$ denote the number of all critical points of index $i$ for $c$. 

A {\it source} ({\it sink}) $v$ of a digraph $\overrightarrow{G}$ means a vertex such that every edge incident to $v$ departs from (resp. enters) $v$.  
For the Reeb digraph of a CWB Morse function, a source and a sink is of degree $1$. 
A {\it transit} vertex of the digraph means a vertex which is not a source or sink.
\begin{Prop} 
\label{prop:4}
\begin{enumerate}
\item \label{prop:4.1} For a CWB Morse function $c:X \rightarrow \mathbb{R}$ on a compact and connected surface $X$ with exactly $l_{\partial X} \geq 0$ boundary connected components and ${\partial}_1 X$ and ${\partial}_2 X$ as above consisting of exactly $l_{{\partial}_1 X} \geq 0$ boundary connected components and exactly $l_{{\partial}_2 X} \geq 0$ boundary connected components, respectively, we have $\chi(X)=n_{0,c}-l_{{\partial}_1 X}-n_{1,c}+n_{2,c}-l_{{\partial}_2 X}$.
\item \label{prop:4.2}
In the situation of {\rm (}\ref{prop:4.1}{\rm)}, above, we can have a CWB Morse function $c:=c_{\rm o}:X \rightarrow \mathbb{R}$ with the same definitions of ${\partial}_1 X$ and ${\partial}_2 X$ such that the number of all critical points is minimal and in such a case with ${\partial}_1 X$ and ${\partial}_2 X$ being non-empty, we have $n_{0,c_{\rm o}}=n_{2,c_{\rm o}}=0$, and $\frac{2-l_{{\partial}_1 X}-l_{{\partial}_2 X}-\chi(X)}{2}$ {\rm (}$2-l_{{\partial}_1 X}-l_{{\partial}_2 X}-\chi(X)${\rm )} gives the genus of $X$ for an orientable {\rm (}resp. a non-orientable{\rm )} surface $X$.
\item \label{prop:4.3} Furthermore, we can deform a CWB Morse function in {\rm (}\ref{prop:4.2}{\rm )} with ${\partial}_1 X$ and ${\partial}_2 X$ being non-empty, by Proposition \ref{prop:3},  to a Morse function whose Reeb digraph has exactly $l_{{\partial}_1 X}$ sources and $l_{{\partial}_2 X}$ sinks and exacty one transit vertex.
In addition, we can deform the function to a Morse function whose Reeb digraph has exactly $l_{{\partial}_1 X}$ sources and $l_{{\partial}_2 X}$ sinks and exactly two transit vertices, and is of 1st Betti number $b_{X,c}${\rm :} $b_{X,c}$ is an arbitrary non-negative integer smaller than or equal to $\frac{2-l_{{\partial}_1 X}-l_{{\partial}_2 X}-\chi(X)}{2}$ {\rm (}$\frac{2-l_{{\partial}_1 X}-l_{{\partial}_2 X}-\chi(X)}{2}${\rm )} for the orientable {\rm (}resp, non-orientable{\rm )} surface $X$. 
\end{enumerate}
\end{Prop}

\section{Main Theorem (\ref{mthm:1.1})}
\label{sec:4}
\begin{Thm}
\label{thm:6}
\begin{enumerate}
\item \label{thm:6.1} Let $f:M \rightarrow {\mathbb{R}}^n$ be an image simple fold map on a closed and connected manifold $M$ with $\dim M \geq n$ and a family $\{a_{\lambda}\}_{\lambda \in {\Lambda}_f}$ of real numbers assigned to the family $\{C_{\lambda}(f(S(f)))\}_{\lambda \in {\Lambda}_f}$ of all connected components of $f(S(f))$ by the following rule.
\begin{itemize}
\item  $a_{{\lambda}_1}<a_{{\lambda}_2}$ if and only if either the following hold.
\begin{itemize}
\item $n=1$. $C_{{\lambda}_1}(f(S(f)))$ and $C_{{\lambda}_2}(f(S(f)))$ are one-points sets by the definition. Let $a_{C_{{\lambda}_i}(f(S(f)))} \in C_{{\lambda}_i}(f(S(f)))$. $a_{C_{{\lambda}_1}(f(S(f)))}<a_{C_{{\lambda}_2}(f(S(f)))}$.
\item $n=2$. $C_{{\lambda}_1}(f(S(f)))$ is in the uniquely defined bounded connected component of ${\mathbb{R}}^n-C_{{\lambda}_2}(f(S(f)))$.
\end{itemize}
\item For each connected component $R_{f(S(f)),{\lambda}_{\rm o}}$ of $f(M)-f(S(f))$, we can choose the non-empty set ${\Lambda}_{f,{\rm o}}$ with ${\sqcup}_{\lambda \in {\Lambda}_{f,{\rm o}}} C_{\lambda}(f(S(f)))=\overline{R_{f(S(f)),{\lambda}_{\rm o}}}^{f(M)}-R_{f(S(f)),{\lambda}_{\rm o}}={\overline{R_{f(S(f)),{\lambda}_{\rm o}}}}^{{\mathbb{R}}^n}-R_{f(S(f)),{\lambda}_{\rm o}}$, uniquely, by the definition. The size of the set $\{a_{\lambda} \mid \lambda \in {\Lambda}_{f,{\rm o}}\}$ is $1$ or $2$. 
\end{itemize}
In this situation, we can have Morse-Bott functions as follows.
\begin{enumerate}
\item We can have at least one Morse function $f_{f(M)}$ on $f(M)$ satisfying the following.
\begin{enumerate}
\item $f_{f(M)} {\mid}_{C_{\lambda}(f(S(f)))}$ is constant and the values are always $a_{\lambda}$.
\item $f_{f(M)}$  has no critical point on $C_{\lambda}(f(S(f)))$.
\item The restriction $f_{f(M)} {\mid}_{\overline{R_{f(S(f)),{\lambda}_{\rm o}}}^{{\mathbb{R}}^n}}=f_{f(M)} {\mid}_{\overline{R_{f(S(f)),{\lambda}_{\rm o}}}^{f(M)}}$ is CWB.
\end{enumerate}
Among such functions, we can have one $f_{f(M),o}$ the number of whose crticial points is minimum.
\item We compose $f$ with $f_{f(M)}$, where the space of the target of $f$ is restricted. These functions are Morse-Bott. In the case of $f_{f(M)}=f_{f(M),o}$, we call the resulting function a {\it characteristic function of the image simple fold map $f$}.
\end{enumerate}
\item \label{thm:6.2} In the case $n=1$, as the resulting characteristic function, we always have a smooth function $\mathcal{A}$-equivalent to the given function $f$.
\item \label{thm:6.3} Cases of Proposition \ref{prop:1} are of specific cases of {\rm (}\ref{thm:6.1}{\rm )}, above. Furthermore, the $\mathcal{A}$-classes of the resulting characteristic Morse-Bott functions are uniquely determined for each of such cases.
\end{enumerate}
\end{Thm}
\begin{proof}

STEP 1 The case $n=1$. \\

$f(M)$ is diffeomorphic to $D^1$ and embedded in the space $\mathbb{R}$ of the target.$f_{f(M)}$ is obtained as a diffeomorphism. Thus we have a desired function. This completes our proof of the case of $n=1$ of (\ref{thm:6.1}) and that of (\ref{thm:6.2}). \\ 
\ \\
STEP 2 The case $n \geq 2$. \\

Desired Morse functions $f_{f(M)}$ and $f_{f(M),o}$ exist, due to fundamental existence theory.  
For fundamental
 theory, see the textbook \cite{milnor2} and see also \cite{golubitskyguillemin}.
By the structure of $f$, we have desired Morse-Bott functions. The criticial set of $f_{f(M)} \circ f$ is represented as the disjoint union of $S(f)$ and $f^{-1}(S(f_{f(M)}))$. 

In the case of a round fold map $f$, $f_{f(M)}$ is obtained as a smooth function $\mathcal{A}$-equivalent to the height function $h_{D^{n}-S^{n-1}}(x)={\Sigma}_{j=1}^n {x_j}^2$, being also a Morse function. This is a case of Proposition \ref{prop:1}.  This completes our proof for the case of $n \geq 2$ of (\ref{thm:6.1}) and that of (\ref{thm:6.3}). \\
\ \\
This completes the proof.
\end{proof}
\begin{Rem}
\label{rem:1}
In \cite{kitazawa7}, a case of $f_{f(M)}$ of Theorem \ref{thm:6} is presented and represented by explicit elementary ({\it real algebraic}) functions. We do not need to understand this well.
This is shortly referred to in Remark \ref{rem:2} again.
\end{Rem}
\section{Main Theorem (\ref{mthm:1.2})}
\label{sec:5}
\begin{Thm}
\label{thm:7}
We abuse the notation of Theorem \ref{thm:5} and consider a map $f:M \rightarrow N$ of Theorem \ref{thm:5}.
\begin{enumerate}
\item
\label{thm:7.1}
 Let $f:M \rightarrow N$ be a simple fold map on a closed manifold $M$ with $\dim M>\dim N \geq 1$ and each bundle $N_{\lambda}(f)$ whose fiber is $D^1$ being trivial and a family $\{a_{\lambda}\}_{\lambda \in {\Lambda}_{q_f}}$ of real numbers assigned to the family $\{C_{\lambda}(f)\}_{\lambda \in {\Lambda}_{q_f}}$ of all connected components of $q_f(S(f))$ by the following rule{\rm :} we call the data $(\{a_{\lambda}\}_{\lambda \in {\Lambda}_{q_f}},\{b_{R_{{\rm o},f}}\}_{R_{{\rm o},f} \subset R_f-q_f(S(f))})$ a {\it skeleton for characteristic Morse functions of $f$}.
\begin{itemize}

\item For each connected component $R_{{\rm o},f}$ of $R_f-q_f(S(f))$, we can choose the non-empty set ${\Lambda}_{q_f,{\rm o}}$ with ${\sqcup}_{\lambda \in {\Lambda}_{q_f,{\rm o}}} C_{\lambda}(f)={\overline{R_{{\rm o},f}}}^{R_f}-R_{{\rm o},f}$, uniquely, by the definition. The size of the set $\{a_{\lambda} \mid \lambda \in {\Lambda}_{q_f,{\rm o}}\}$ is $1$ or $2$ and to $R_{{\rm o},f}$ yielding the one-element set {\rm (}two-element set{\rm )}, a number $b_{R_{{\rm o},f}}=1$ or $b_{R_{{\rm o},f}}=2$ {\rm (}resp. $b_{R_{{\rm o},f}}=0${\rm )} is assigned. 
\item The following relations must hold.
\begin{itemize}
\item  Let the fiber of the bundle $N_{{\lambda}_0}(f)$ be $D^1$.
There may exist two distinct connected components $R_{{\rm o},f,1}$ and $R_{{\rm o},f,2}$ of $R_f-q_f(S(f))$ whose closures in $R_f$ and $N_{{\lambda}_0}(f)$ intersect. Furthermore, for such connected components, the following must hold.
\begin{itemize}
\item If $b_{R_{{\rm o},f,1}}=0$ and $b_{R_{{\rm o},f,2}}=0$, then the size of the set $\{a_{\lambda} \mid \lambda \in {\Lambda}_{q_f,{\rm o},1} \bigcup  {\Lambda}_{q_f,{\rm o},2}\}$ is $3$ and each element $a_{\lambda} \in \{a_{{\lambda}_1}\mid  {\lambda}_1 \in{\Lambda}_{q_f,{\rm o},1}\} \bigcap \{a_{{\lambda}_2}\mid  {\lambda}_2 \in{\Lambda}_{q_f,{\rm o},2}\}$ is $a_{{\lambda}_0}$, where ${\Lambda}_{q_f,{\rm o},i}$ denotes ${\Lambda}_{q_f,{\rm o}}$ for $R_{{\rm o},f}:=R_{{\rm o},f,i}$.
\item  If $b_{R_{{\rm o},f,1}}=0$ and $b_{R_{{\rm o},f,2}}=1$, then the maximum of $\{a_{\lambda} \mid \lambda \in {\Lambda}_{q_f,{\rm o},1}\}$ is not equal to $a_{{\lambda}_0}$.
\item  If $b_{R_{{\rm o},f,1}}=0$ and $b_{R_{{\rm o},f,2}}=2$, then the minimum of $\{a_{\lambda} \mid \lambda \in {\Lambda}_{q_f,{\rm o},1}\}$ is not equal to $a_{{\lambda}_0}$.
\item  If $b_{R_{{\rm o},f,1}}=1$ and $b_{R_{{\rm o},f,2}} \neq 0$, then $b_{R_{{\rm o},f,2}}=2$.
\item  If $b_{R_{{\rm o},f,1}}=2$ and $b_{R_{{\rm o},f,2}} \neq 0$, then $b_{R_{{\rm o},f,2}}=1$.
\end{itemize} 
\item  Let the fiber of the bundle $N_{{\lambda}_0}(f)$ be $K$.
There exists a connected component $R_{{\rm o},f,1}$ of $R_f-q_f(S(f))$ whose closure in $R_f$ and $S_{C_{{\lambda}_0}(f)}$ intersect. There exists at least one connected component $R_{{\rm o},f,2}$ of $R_f-q_f(S(f))$ whose closure in $R_f$ and $A_{C_{{\lambda}_0}(f)}$ intersect. For such connected components. the following must hold.
\begin{itemize}
\item The five cases as presented in the case where the fiber of the bundle $N_{{\lambda}_0}(f)$ is $D^1$.
\item  If $b_{R_{{\rm o},f,1}}=1$ and $b_{R_{{\rm o},f,2}}=0$, then the maximum of $\{a_{\lambda} \mid \lambda \in {\Lambda}_{q_f,{\rm o},1}\}$ is not equal to $a_{{\lambda}_0}$.
\item  If $b_{R_{{\rm o},f,1}}=2$ and $b_{R_{{\rm o},f,2}}=0$, then the minimum of $\{a_{\lambda} \mid \lambda \in {\Lambda}_{q_f,{\rm o},1}\}$ is not equal to $a_{{\lambda}_0}$.
\end{itemize} 
\end{itemize}
\end{itemize}
In this situation, we can have Morse-Bott functions as follows.
\begin{enumerate}
\item \label{thm:7.1.1} We can have at least one CMB Morse function $f_{R_{{\rm o},f}}$ on each compact and connected manifold ${\overline{R_{{\rm o},f}}}^{R_f}$, with the following.
\begin{enumerate}
\item $f_{R_{{\rm o},f}} {\mid}_{C_{\lambda}(f)}$ is a constant function and the values are always $a_{\lambda}$, for $\lambda \in {\Lambda}_{q_f,{\rm o}}$.
\item $f_{R_{{\rm o},f}}$ has no critical point on $C_{\lambda}(f)$ for $\lambda \in {\Lambda}_{q_f,{\rm o}}$.
\item The minimum of $f_{R_{{\rm o},f}}$ is smaller than the unique value in $\{a_{\lambda} \mid \lambda \in {\Lambda}_{q_f,{\rm o}}\}$ in the case $b_{R_{{\rm o},f,1}}=1$.
\item The maximum of $f_{R_{{\rm o},f}}$ is greater than the unique value in $\{a_{\lambda} \mid \lambda \in {\Lambda}_{q_f,{\rm o}}\}$ in the case $b_{R_{{\rm o},f,1}}=2$.
\item Consider two distinct connected components $R_{{\rm o},f,1}$ and $R_{{\rm o},f,2}$ of $R_f-q_f(S(f))$ with the following.
\begin{itemize}
\item Their closures in $R_f$ intersect.
\item They do not contain arms $A_{C_{\lambda}(f)}$ of a common connected component $C_{\lambda}(f)$ of $q_f(S(f))$.  
\end{itemize}  
We can extend the functions $f_{R_{{\rm o},f}}:=f_{R_{{\rm o},f,i}}$ on ${\overline{R_{{\rm o},f,i}}}^{R_f}$ as a Morse function on the new manifold ${\bigcup}_{i=1}^2 {\overline{R_{{\rm o},f,i}}}^{R_f}$ with no critical point on ${\bigcap}_{i=1}^2 {\overline{R_{{\rm o},f,i}}}^{R_f}$. Thus we have the unique global function $f_{R_f}:R_f \rightarrow \mathbb{R}$.
\end{enumerate}
\item \label{thm:7.1.2} Among such functions, we can have ones $f_{R_{{\rm o},f},O}$ the numbers of whose crticial points are minimal. We also have the new global function $f_{R_{f},O}:R_f \rightarrow \mathbb{R}$ uniquely as above.
\item \label{thm:7.1.3} We compose $q_f$ with the global functions $f_{R_f}$. The resulting functions are Morse-Bott. In the case we have a function $f_{R_{{\rm o},f},O}$ as above, we call the resulting function a {\rm characteristic function of the simple fold map $f$}.
\end{enumerate}


\item \label{thm:7.2} Cases of Theorem \ref{thm:6} with $\dim M>n$ are of specific cases. 
\end{enumerate}
\end{Thm}
\begin{proof}
We prove the statement (\ref{thm:7.1}). 

A skeleton for characteristic Morse functions of $f$ presents data to construct a family of Morse functions $f_{R_{{\rm o},f}}$ in (\ref{thm:7.1.1}). We have this by elementary arguments on existence of Morse functions referred to in the proof of Theorem \ref{thm:6} and the structure of the map $f$. Accordingly, in addition to the property (\ref{thm:7.1.1}), we have the property (\ref{thm:7.1.2}). By respecting local properties of the maps $f$ and $q_f$ in Theorem \ref{thm:5}, we deform $f_{R_{{\rm o},f}}$ slightly, suitably, and have the property (\ref{thm:7.1.3}). 

We prove the statement (\ref{thm:7.2}). Due to the structure of the map $f$, by using $f_{f(M),o}$, we can define $f_{R_{{\rm o},f}}$ uniquely and canonically by the relation $f_{f(M),o}=\bar{f} \circ f_{R_{{\rm o},f}}$.

This completes the proof.
\end{proof}
\begin{Def}
\label{def:5}
In Theorem \ref{thm:7}, the number of all critical points of the function $f_{R_{{\rm o},f},O}$ is $0$ or $1$, then $R_{{\rm o},f}$ is said to be {\it non-essential}.
\end{Def}
\begin{Cor}
\label{cor:1}
In Definition \ref{def:5}, for each non-essential region $R_{{\rm o},f}$, the following hold.
\begin{enumerate}
\item The number of all critical points of the function $f_{R_{{\rm o},f},O}$ is $0$ if and only if the following two hold.
\begin{enumerate}
\item ${\overline{R_{{\rm o},f}}}^{R_f}$ is a cylinder, or diffeomorphic to the product of an {\rm (}$n-1${\rm )}-dimensional closed and connected manifold and $D^1$. 
\item $b_{R_{{\rm o},f}}=0$.
\end{enumerate}
In this case, $R_{{\rm o},f}$ is said to be a cylinder region or of {\rm the type C}.
\item Suppose that  ${\overline{R_{{\rm o},f}}}^{R_f}-{R_{{\rm o},f}}$ is connected. The number of all critical points of the function $f_{R_{{\rm o},f},O}$ is $1$ if and only if ${\overline{R_{{\rm o},f}}}^{R_f}$ is diffeomorphic to $D^n$. In this case, $R_{{\rm o},f}$ is said to be a disk region or of {\rm the type D}.
\end{enumerate}
\end{Cor}
This is of elementary facts from theory of Morse functions with (the proof of) Theorem \ref{thm:7}.
\begin{Cor}
\label{cor:2}
In Theorem \ref{thm:7} {\rm (}\ref{thm:7.2}{\rm )}, for a round fold map $f:M \rightarrow {\mathbb{R}}^n$ , each $R_{{\rm o},f}$ is either of the type C or the type D.
\end{Cor}
\section{Additional theorems with examples.}
\label{sec:6}
\subsection{An additional theorem.}
We construct a digraph $\overrightarrow{G_{f,R_f-q_f(S(f))}}$ associated to a simple fold map $f$ of Theorem \ref{thm:7} as follows. We abuse the notation. For similar objects, see \cite{saeki3} and see also \cite[Section 5]{kobayashisaeki}.
\begin{itemize}
\item The set of all of its vertices is the disjoint union of the set of all connected components $R_{o,f}$ which are not of the type C  and the set of all connected components $C_{\lambda}(f)$ of $q_f(S(f))$.
\item The set of all of its edges is the set of all pairs of either of the following forms.
\begin{itemize}
\item $(C_{{\lambda}_0}(f),R_{{\rm o},f})$ satisfying that $R_{o,f}$ is not of the type C (${\lambda}_0 \in {\Lambda}_{q_f,{\rm o}}$) and that $C_{{\lambda}_0}(f) \subset {\overline{R_{{\rm o},f}}}^{R_f}-{R_{{\rm o},f}}$.
\item $(C_{{\lambda}_{0,1}}(f),C_{{\lambda}_{0,2}}(f))$ such that $R_{o,f}$ is of the type C and satisfies ${\overline{R_{{\rm o},f}}}^{R_f}-{R_{{\rm o},f}}=C_{{\lambda}_{0,1}}(f) \sqcup C_{{\lambda}_{0,2}}(f)$.
\end{itemize}
\end{itemize}
 Furthermore, each edge is defined to be an edge connecting the vertex $C_{{\lambda}_0}(f)$ and $R_{{\rm o},f}$ or the two vertices $C_{{\lambda}_{0,1}}(f)$ and $C_{{\lambda}_{0,2}}(f)$ and oriented by the following rule.
\begin{itemize}
\item In the case of an edge connecting the vertex $C_{{\lambda}_0}(f)$ and $R_{{\rm o},f}$.
\begin{itemize}
\item In the case either $b_{R_{{\rm o},f}}=2$, or $b_{R_{{\rm o},f}}=0$ with the minimum of $\{a_{\lambda} \mid \lambda \in {\Lambda}_{q_f,{\rm o}}\}$ being $a_{{\lambda}_0}$, the edge is oriented from the vertex $C_{{\lambda}_0}(f)$ to the vertex $R_{{\rm o},f}$. The value of $c_{G_{f,R_f-q_f(S(f))}}$ at  $C_{{\lambda}_0}(f)$ is $a_{{\lambda}_0}$ and the value of $c_{G_{f,R_f-q_f(S(f))}}$ at $R_{{\rm o},f}$ is a value greater than $a_{{\lambda}_0}$. Furthermore, the value of $c_{G_{f,R_f-q_f(S(f))}}$ at $R_{{\rm o},f}$ is smaller than the maximum of $\{a_{\lambda} \mid \lambda \in {\Lambda}_{q_f,{\rm o}}\}$ if the maximum is greater than $a_{{\lambda}_0}$.
\item In the case either $b_{R_{{\rm o},f}}=1$, or $b_{R_{{\rm o},f}}=0$ with the maximum of $\{a_{\lambda} \mid \lambda \in {\Lambda}_{q_f,{\rm o}}\}$ being $a_{{\lambda}_0}$, the edge is oriented from the vertex $R_{{\rm o},f}$ to the vertex $C_{{\lambda}_0}(f)$. The value of $c_{G_{f,R_f-q_f(S(f))}}$ at  $C_{{\lambda}_0}(f)$ is $a_{{\lambda}_0}$ and the value of $c_{G_{f,R_f-q_f(S(f))}}$ at $R_{{\rm o},f}$ is a value smaller than $a_{{\lambda}_0}$. Furthermore, the value of $c_{G_{f,R_f-q_f(S(f))}}$ at $R_{{\rm o},f}$ is greater than the minimum of $\{a_{\lambda} \mid \lambda \in {\Lambda}_{q_f,{\rm o}}\}$ if the minimum is smaller than $a_{{\lambda}_0}$.
\end{itemize}
\item In the case of an edge connecting the two vertices $C_{{\lambda}_{0,1}}(f)$ and $C_{{\lambda}_{0,2}}(f)$, it is oriented from the vertex $C_{{\lambda}_{0,1}}(f)$ ($C_{{\lambda}_{0,2}}(f)$) to the vertex $C_{{\lambda}_{0,2}}(f)$ (resp. $C_{{\lambda}_{0,1}}(f)$) if and only if for  $R_{o,f}$ being of the type C with ${\overline{R_{{\rm o},f}}}^{R_f}-{R_{{\rm o},f}}=C_{{\lambda}_{0,1}}(f) \sqcup C_{{\lambda}_{0,2}}(f)$, $a_{{\lambda}_{0,1}} \leq a_{{\lambda}_{0,2}}$ (resp. $a_{{\lambda}_{0,2}} \leq a_{{\lambda}_{0,1}}$).
\end{itemize}
\begin{Def}
The digraph $\overrightarrow{G_{f,R_f-q_f(S(f))}}$ is called the {\it incidence graph on the singularities
 for the simple fold map $f$} or the {\it ISSF-graph of $f$}. For vertices of this, we use $v_{R_{o,f}}$ and $v_{C_{\lambda}(f)}$ instead of $R_{o,f}$ and $C_{\lambda}(f)$, respectively. 
\end{Def}

\begin{Thm}
\label{thm:8}
For a simple fold map $f$ of Theorem \ref{thm:7}, we have its characteristic Morse-Bott function $f_{{\rm C},f_{R_{f},O}}:=f_{R_{f},O} \circ q_f$ with its Reeb digraph $\overrightarrow{R_{f_{{\rm C},f_{R_{f},O}}}}$ being obtained in the following ways. We abuse the notation.  Let $a_{\min,{\Lambda}_{q_f,{\rm o}}}$ {\rm (}$a_{\max,{\Lambda}_{q_f,{\rm o}}}${\rm )} denote the minimum {\rm (}resp. maximum{\rm )} of $\{a_{\lambda} \mid \lambda \in {\Lambda}_{q_f,{\rm o}}\}$.
\begin{enumerate}
\item \label{thm:8.1} {\rm (}The case $n \geq 3$.{\rm )} Let $n=3$. According to the following rule, replace the vertex $v_{R_{o,f}}$ of the ISSF-graph of $f$ for each region $R_{{\rm o},f}$ which is not non-essential, by a suitable path digraph $\overrightarrow{G_{{\rm P},v_{R_{o,f}}}}$.
\begin{enumerate}
\item \label{thm:8.1.1} Consider the region $R_{{\rm o},f}$ which is not non-essential and satisfies $b_{R_{{\rm o},f}}=0$. Choose any closed connected subspace $\{t \mid a_{{\Lambda}_{q_f,{\rm o}},1}\leq t \leq a_{{\Lambda}_{q_f,{\rm o}},2}\}$ of $\{t \mid a_{\min,{\Lambda}_{q_f,{\rm o}}}<t<a_{\max,{\Lambda}_{q_f,{\rm o}}}\}$ and we choose a suitable path digraph $\overrightarrow{G_{{\rm P},v_{R_{o,f}}}}$ with the image of the function $c_{G_{{\rm P},v_{R_{o,f}}}}$ being  $\{t \mid a_{{\Lambda}_{q_f,{\rm o}},1}\leq t \leq a_{{\Lambda}_{q_f,{\rm o}},2}\}$.
\item \label{thm:8.1.2} Consider the region $R_{{\rm o},f}$ which is not non-essential and satisfies $b_{R_{{\rm o},f}}=1$. Choose any closed connected subspace $\{t \mid a_{{\Lambda}_{q_f,{\rm o}},1}\leq t \leq a_{{\Lambda}_{q_f,{\rm o}},2}\}$ of $\{t \mid t>a_{\min,{\Lambda}_{q_f,{\rm o}}}\}$ and we choose a suitable path digraph $\overrightarrow{G_{{\rm P},v_{R_{o,f}}}}$ with the image of the function $c_{G_{{\rm P},v_{R_{o,f}}}}$ being $\{t \mid a_{{\Lambda}_{q_f,{\rm o}},1}\leq t \leq a_{{\Lambda}_{q_f,{\rm o}},2}\}$ and the unique vertex $v_{R_{{\rm o},f},\min}$ satisfying $c_{G_{{\rm P},v_{R_{o,f}}}}(v_{R_{{\rm o},f},\min})=a_{\min,{\Lambda}_{q_f,{\rm o}}}$ is of degree $1$.
\item \label{thm:8.1.3} Consider the region $R_{{\rm o},f}$ which is not non-essential and satisfies $b_{R_{{\rm o},f}}=2$. Choose any closed connected subspace $\{t \mid a_{{\Lambda}_{q_f,{\rm o}},1}\leq t \leq a_{{\Lambda}_{q_f,{\rm o}},2}\}$ of $\{t \mid t<a_{\max,{\Lambda}_{q_f,{\rm o}}}\}$ and we choose a suitable path digraph $\overrightarrow{G_{{\rm P},v_{R_{o,f}}}}$ with the image of the function $c_{G_{{\rm P},v_{R_{o,f}}}}$ being $\{t \mid a_{{\Lambda}_{q_f,{\rm o}},1}\leq t \leq a_{{\Lambda}_{q_f,{\rm o}},2}\}$ and the unique vertex $v_{R_{{\rm o},f},\max}$ satisfying $c_{G_{{\rm P},v_{R_{o,f}}}}(v_{R_{{\rm o},f},\max})=a_{\max,{\Lambda}_{q_f,{\rm o}}}$ is of degree $1$.
\end{enumerate}
\item \label{thm:8.2} {\rm (}The case $n=2$.{\rm )} Let $n=2$. Replace  the vertex $v_{R_{o,f}}$ of the ISSF-graph of $f$ for each region $R_{{\rm o},f}$ which is not non-essential, by a path digraph $\overrightarrow{G_{{\rm P},v_{R_{o,f}}}}$ with exactly one edge, as presented in {\rm (}\ref{thm:8.1.2}, \ref{thm:8.1.3}{\rm )}, and do not change the vertex and its small neighborhood in  {\rm (}\ref{thm:8.1.1}{\rm )}.
\item \label{thm:8.3} {\rm (}The case $n=2$.{\rm )} Let $n=2$.  Replace  the vertex $v_{R_{o,f}}$ of the ISSF-graph of $f$ for each region $R_{{\rm o},f}$ which is not non-essential, by a path digraph $\overrightarrow{G_{{\rm P},v_{R_{o,f}}}}$ with exactly one edge, as presented in {\rm (}\ref{thm:8.1.2}, \ref{thm:8.1.3}{\rm )}. Change the vertex and its small neighborhood in {\rm (}\ref{thm:8.1.1}{\rm )} as follows. 
\begin{enumerate}
\item Choose an arbitrary non-negative integer $g^{\prime} \leq g({\overline{R_{{\rm o},f}}}^{R_f})$, where $g({\overline{R_{{\rm o},f}}}^{R_f})$ is as follows.
\begin{itemize}
\item $g({\overline{R_{{\rm o},f}}}^{R_f})$ is the genus of ${\overline{R_{{\rm o},f}}}^{R_f}$ for the orientable compact and connected surface ${\overline{R_{{\rm o},f}}}^{R_f}$.
\item $g({\overline{R_{{\rm o},f}}}^{R_f})$ is half the genus of ${\overline{R_{{\rm o},f}}}^{R_f}$ for the non-orientable compact and connected surface ${\overline{R_{{\rm o},f}}}^{R_f}$.
\end{itemize}
\item Choose any closed connected subspace $\{t \mid a_{{\Lambda}_{q_f,{\rm o}},1}\leq t \leq a_{{\Lambda}_{q_f,{\rm o}},2}\}$ of $\{t \mid a_{\min,{\Lambda}_{q_f,{\rm o}}}<t<a_{\max,{\Lambda}_{q_f,{\rm o}}}\}$ and we choose $g^{\prime}+1$ path digraphs $\overrightarrow{G_{{\rm P},v_{R_{o,f}},j^{\prime}}}$ each of which has exactly one edge and which is indexed by integers {\rm (}$1 \leq j^{\prime} \leq g^{\prime}+1${\rm )} with the images of the functions $c_{G_{{\rm P},v_{R_{o,f}},j^{\prime}}}$ being $\{t \mid a_{{\Lambda}_{q_f,{\rm o}},1}\leq t \leq a_{{\Lambda}_{q_f,{\rm o}},2}\}$. Note that in the specific case $g^{\prime}=0$, we do as in the original case {\rm (}\ref{thm:8.1.1}{\rm )}.
\end{enumerate}
\end{enumerate}
\end{Thm}
\begin{proof}


We prove (\ref{thm:8.1}). We can choose desired strongly ordered CWB Morse functions $f_{R_{{\rm o},f},O}$ and a desired Morse function $f_{R_{f},O}$ of Theorem \ref{thm:7} (\ref{thm:7.1.2}).  

By Theorem \ref{thm:7} (\ref{thm:7.1.3}) with Corollary \ref{cor:1} and Definition \ref{def:5}, we have a desired Morse-Bott function. Note that we can scale the functions to have desired critical values. Note also that for the Reeb digraph, we also apply Proposition \ref{prop:3} and respect the assumption $n \geq 3$.

For this, see also \cite{marzantowiczmichalak, michalak1, michalak2} for example.

This completes the proof of (\ref{thm:8.1}).

We prove (\ref{thm:8.2}). By the fundamental theory on Morse functions on closed surfaces and their Reeb digraphs, discussed in \cite{michalak1, michalak2}, with Propositions \ref{prop:3} and \ref{prop:4}, we have desired CWB Morse functions $f_{R_{{\rm o},f},O}$ and a desired Morse function $f_{R_{f},O}$ of Theorem \ref{thm:7} (\ref{thm:7.1.2}) to have our desired Morse-Bott function as in the case of (\ref{thm:8.1}).

We prove (\ref{thm:8.3}). By the fundamental theory on Morse functions on closed surfaces and their Reeb digraphs, discussed in \cite{michalak1, michalak2}, with Propositions \ref{prop:3} and \ref{prop:4}, we have a desired CWB Morse functions $f_{R_{{\rm o},f},O}$ and a Morse function $f_{R_{f},O}$ of Theorem \ref{thm:7} (\ref{thm:7.1.2}) to have our desired Morse-Bott function whose Reeb digraph is as presented in the statement, in the same way.



This completes the proof.
\end{proof}

\subsection{Examples.}
Special generic maps on closed manifolds into $\mathbb{R}$ are Morse functions in Reeb's theorem (\cite{reeb}). Explicit classifications of such functions are in \cite{saeki5} for example. 
Closed manifolds admitting special generic maps into ${\mathbb{R}}^2$ are discussed and classified in \cite{saeki2}. Special generic maps into ${\mathbb{R}}^2$ on closed and connected manifolds whose dimensions are at least $3$ are classified up to certain equivalences, for certain cases, in \cite{yamamoto}. We explain related studies in \cite{saeki2, yamamoto}.

We review related history.
\begin{Thm}
\label{thm:9}
A closed, connected and orientable manifold of dimension $m=3,4,5$ admits a special generic map into ${\mathbb{R}}^2$ if and only if it is diffeomorphic to $S^m$ or a manifold of the form ${\sharp}_{j=1}^l (S^1 \times S^{m-1})$ {\rm (}$l>0${\rm )}. 
\end{Thm}

\begin{Thm}
\label{thm:10}
For each compact, connected and orientable surface $S$ whose boundary is non-empty and whose fundamental group ${\pi}_1(S)$ is of rank $l \geq 0$, we have a closed, connected and orientable manifold M of dimension $m \geq 3$ admiting a special generic map $f:M \rightarrow {\mathbb{R}}^2$ with $R_f$ being homeomorphic to $S$ if and only if it is diffeomorphic to $S^m$ in the case $l=0$ and a manifold of the form ${\sharp}_{j=1}^l (S^1 \times S^{m-1})$ in the case $l>0$. On the other hand, for a manifold $M:=S^m$ and a manifold $M^m$ of the form ${\sharp}_{j=1}^l (S^1 \times S^{m-1})$ with $l>0$ and a special generic map $f:M \rightarrow {\mathbb{R}}^2$, $R_f$ is homeomorpic to compact, connected and orientable surface $S$ whose boundary is non-empty and whose fundamental group ${\pi}_1(S)$ is of rank $l \geq 0$.
\end{Thm}
We can have another equivalent relation on the family of smooth maps. We use the quotient map $q_c:X \rightarrow R_c$ onto the Reeb space $R_c$ of $X$ for a smooth map $c:X \rightarrow Y$. This equivalence class is considered in classifying simple fold maps on $3$-dimensional closed and orientable manifolds into surfaces in \cite{saeki4}, with \cite{saeki3}, for example.
\begin{Def}
Two smooth maps $c_1:X_1 \rightarrow Y_1$ and $c_2:X_2 \rightarrow Y_2$ are said to be {\it quasi-$\mathcal{A}$-equivalent} or {\it $\mathcal{QA}$-equivalent} if and only if there exits a diffeomorphism ${\phi}_X:X_1 \rightarrow X_2$ and a homeomorphism ${\phi}_Y:R_{c_1} \rightarrow R_{c_2}$ with ${\phi}_Y \circ q_{c_1}=q_{c_2} \circ {\phi}_X$.
 \end{Def}
\begin{Thm}
\label{thm:11}
In Theorem \ref{thm:10}, in the case $m=3,4,5$, the $\mathcal{QA}$-equivalence class of each special generic map is determined by the Reeb space $R_f$ homeomorphic to $S$ {\rm (}up to homeomorphism{\rm )}.
\end{Thm}

Except the specific cases in the 1st section, special generic maps on closed, connected, and orientable manifolds whose dimensions are at least $3$ into ${\mathbb{R}}^2$ can not be realized as image simple fold maps into ${\mathbb{R}}^2$, up to $\mathcal{QA}$-equivalence. More preisely, a special generic map $f:M \rightarrow {\mathbb{R}}^2$ of Theorem \ref{thm:11} can be realized as an image simple fold map into ${\mathbb{R}}^2$, up to $\mathcal{QA}$-equivalence, if and only if $S$ is of genus $0$.
 
We investigate characteristic Morse-Bott functions of such special generic maps on $3$, $4$, or $5$-dimensional closed, connected, and orientable manifolds for such cases.
Theorem \ref{thm:12} is our related new result.
\begin{Thm}
\label{thm:12}
We have characteristic Morse-Bott functions $f_{R_{{\rm o},f},O}$ of a special generic map $f:M \rightarrow {\mathbb{R}}^2$ of Theorem \ref{thm:11} on an manifold $M$ of dimension $m \geq 2$ as follows.
\begin{enumerate}
\item \label{thm:12.1} A function $f_{R_{{\rm o},f},O}:=f_{R_{{\rm o},1,f},O}$ whose critical value set consists of exactly three critical values and which is represented as the composition of a smooth embedding of $M$ into ${\mathbb{R}}^{m+2}$ with ${\pi}_{m+2,1}$. This is also a case of Theorem \ref{thm:8} {\rm (}\ref{thm:8.2}{\rm )}. 
\item \label{thm:12.2} A function $f_{R_{{\rm o},f},O}:=f_{R_{{\rm o},2,f},O}$ whose critical value set consists of exactly four critical values and which is represented as the composition of an embedding $M$ into ${\mathbb{R}}^{m+2}$ with ${\pi}_{m+2,1}$. Furthermore, in this case, $M$ is the zero set of the form $\{(x_1,x_2,y_1,\ldots y_{m}) \mid (x_1-p_1)(p_2-x_1)-{y_1}^2=0, (x_2-p_3)(p_4-x_2)f_{\rm Circle}(x_1,x_2)-{\Sigma}_{j=1}^{m-1} {y_{j+1}}^2=0\}$, with the following.
\begin{enumerate}
\item $p_1<p_2$ and $p_3<p_4$.
\item $f_{\rm Circle}(x_1,x_2)$ is of the form of the product of finitely many functions of the following forms.
\begin{enumerate}
\item ${(\frac{p_2-p_1}{4})}^2-{(x_1-p_1)}^2-{(x_2-p_{1,j})}^2$ with $p_3+\frac{p_2-p_1}{2}<p_{1,j}<p_4-\frac{p_2-p_1}{2}$ and $|p_{1,j_1}-p_{1,j_2}|>\frac{p_2-p_1}{2}$ for any distinct labels $j_1$ and $j_2$.
\item ${(\frac{p_1-p_2}{2})}^2-{(x_1-p_2)}^2-{(x_2-p_{2,j})}^2$ with $p_3+\frac{p_2-p_1}{2}<p_{2,j}<p_4-\frac{p_2-p_1}{2}$ and $|p_{2,j_1}-p_{2,j_2}|>\frac{p_2-p_1}{2}$ for any distinct labels $j_1$ and $j_2$.
\item ${(\frac{p_2-p_1}{4})}^2-{(x_1-\frac{p_1+p_2}{2})}^2-{(x_2-p_{3,j})}^2$ satisfying the constraints $p_{3,j} \neq p_{1,j_{3,1}}$ and $p_{3,j} \neq p_{2,j_{3,2}}$ for any labels $j_{3,1}$ and $j_{3,2}$ and $|p_{3,j_1}-p_{3,j_2}|>\frac{p_2-p_1}{2}$ for any distinct labels $j_1$ and $j_2$.  
\end{enumerate}
\end{enumerate}
 This is also a case of Theorem \ref{thm:8} {\rm (}\ref{thm:8.3}{\rm )}. 
\end{enumerate}
\end{Thm}
\begin{proof}
STEP 1 We prove (\ref{thm:12.1}). \\
\ \\
On each closed, connected and orientable surface $X:=S$ whose boundary $\partial X=\partial S$ is represented as the disjoint union of ${\partial}_1 X={\partial}_1 S$ and ${\partial}_2 X={\partial}_2 S$, each of which is also the disjoint union of finitely many circles, we have a CWB Morse function $c_{\rm o}:=c_{S,{\rm o}}:S \rightarrow \mathbb{R}$ as presented  in Proposition \ref{prop:4} satisfying the following in addition.
\begin{itemize}
\item The critical value set consists of exactly one point.
\item The CWB Morse function is represented as the composition of a smooth embedding into ${\mathbb{R}}^3$ with ${\pi}_{3,1}$.
\end{itemize}
This is due to \cite[Theorem 4.1]{morishitasaeki}. For this, see also \cite{kudryavtseva} for example.
By considering $f_{R_{{\rm o},1,f},O}:=c_{S,{\rm o}} \circ q_f$, we have a desired function. This is also a case of Theorem \ref{thm:8} (\ref{thm:8.2}) by the definition. \\
\ \\
STEP 2 We prove (\ref{thm:12.2}). \\
\ \\
Consider the image ${\pi}_{m+2,2} {\mid}_M$ ($M=\{(x_1,x_2,y_1,\ldots y_{m}) \mid (x_1-p_1)(p_2-x_1)-{y_1}^2=0, (x_2-p_3)(p_4-x_2)f_{\rm Circle}(x_1,x_2)-{\Sigma}_{j=1}^{m-1} {y_{j+1}}^2=0\}$). To complete the proof, we prove that $M$ is a smooth submanifold of ${\mathbb{R}}^{m+2}$ by using implicit function theorem and see that by local structures of the manifold $M$ and the maps, ${\pi}_{m+2,1} {\mid}_M$ is Morse-Bott. This is essentially in the preprint \cite{kitazawa7}, where we do not asssume related knowledge. \\
\ \\
STEP 2-1 $M$ is a smooth submanifold of ${\mathbb{R}}^{m+2}$. \\
\ \\
The author has presented \cite{kitazawa7} based on the article \cite{kitazawa6} of the author and \cite{kitazawa6} may help us to understand the argument as follows. 

We define the functions $z_1$ and $z_2$ on ${\mathbb{R}}^{m+2}$, by $z_1(x_1,x_2,y_1,\ldots y_m)=(x_1-p_1)(p_2-x_1)-{y_1}^2$ and $z_2(x_1,x_2,y_1, \ldots y_m)=(x_2-p_3)(p_4-x_2)f_{\rm Circle}(x_1,x_2)-{\Sigma}_{j=1}^{m-1} {y_{j+1}}^2$.

At each point $(x_{1,0},x_{2,0},y_{1,0},\ldots y_{m,0}) \in M$ mapped to the point  with $y_{1,0}>0$ and ${\Sigma}_{j=1}^{m-1} {y_{j+1.0}}^2>0$, we consider partial derivatives $\frac{\partial z_1}{\partial y_1}$ and  $\frac{\partial z_2}{\partial y_j}$ for some $2 \leq j \leq m$ and the values at the point are not $0$. We can understand that the rank of the differential of the map $z:=(z_1,z_2):{\mathbb{R}}^{m+2} \rightarrow {\mathbb{R}}^2$ there is $2$.

At each point $(x_{1,0},x_{2,0},y_{1,0},\ldots y_{m,0}) \in M$ mapped to the point  with $y_{1,0}=0$ and ${\Sigma}_{j=1}^{m-1} {y_{j+1.0}}^2>0$, we consider partial derivatives $\frac{\partial z_1}{\partial x_2}$ and  $\frac{\partial z_2}{\partial y_j}$ for some $2 \leq j \leq m$ and the values at the point are not $0$. We can understand that the rank of the differential of the map $z:=(z_1,z_2)$ there is $2$.

At each point $(x_{1,0},x_{2,0},y_{1,0},\ldots y_{m,0}) \in M$ mapped to the point  with $y_{1,0}>0$ and ${\Sigma}_{j=1}^{m-1} {y_{j+1.0}}^2=0$, we consider partial derivatives $\frac{\partial z_1}{\partial y_1}$ and  $\frac{\partial z_2}{\partial x_j}$ for some $1 \leq j \leq 2$ and the values at the point are not $0$. 
For understanding of the value $\frac{\partial z_2}{\partial x_j}$ there, \cite[Proof of Main Theorem 1]{kitazawa5} may help us.
We can understand that the rank of the differential of the map $z:=(z_1,z_2)$ there is $2$.

At each point $(x_{1,0},x_{2,0},y_{1,0},\ldots y_{m,0}) \in M$ mapped to the point  with $y_{1,0}=0$ and ${\Sigma}_{j=1}^{m-1} {y_{j+1.0}}^2=0$, we consider partial derivatives $\frac{\partial z_1}{\partial x_{1}}$ and  $\frac{\partial z_2}{\partial x_{j}}$ for some $1 \leq j \leq 2$ and the values at the point are not $0$. 
For this, \cite[Proof of Main Theorem 1]{kitazawa5} may help us again. By the so-called transversality of the intersections of the curves, we can see that the rank of the differential of the map $z:=(z_1,z_2)$ there is $2$. \\
\ \\
This completes the proof of the fact that $M$ is a smooth submanifold of ${\mathbb{R}}^{m+2}$.


\ \\
STEP 2-2  ${\pi}_{m+2,1} {\mid}_M$ is a Morse-Bott function. \\
\ \\
By the local structures of $M$ and ${\pi}_{m+2,1} {\mid}_M$, with some fundamental and general theory explained in \cite{kollar} (\cite[Discussion 14]{kollar}) and \cite{lellis} for example, we also have a desired Morse-Bott function ${\pi}_{m+2,1} {\mid}_M$ and it has exactly four critical values. This is also a case of Theorem \ref{thm:8} (\ref{thm:8.3}) by the definition. \\
\ \\
This completes the proof.
\end{proof}
We give additional exposition on Theorem \ref{thm:12} (\ref{thm:12.2}), Remark \ref{rem:2}. We do not need to understand the preprint \cite{kitazawa8}, appearing there.
\begin{Rem}
\label{rem:2}
In Theorem \ref{thm:12} (\ref{thm:12.2}), a characteristic Morse-Bott function $f_{R_{{\rm o},2,f},O}$ of a special generic map $f:M \rightarrow {\mathbb{R}}^2$ of Theorem \ref{thm:11} on an manifold $M$ of dimension $m \geq 2$ is given as a {\it real algebraic} function.

Related to this, in \cite{kitazawa8}, we have given real algebraic realizations of round fold maps of codimension $-1$ of a certain class. More precisely, there, the subclass of round fold maps of Theorem \ref{thm:3}, consisting of all such maps with the Reeb digraphs of their page functions being realized as the compositions of the embeddings into the plane with ${\pi}_{2,1}$: here Reeb digraphs are for the functions $c_G:G \rightarrow \mathbb{R}$ associated to the digraphs $\overrightarrow{G}$. We also have real algebraic characteristic Morse-Bott functions of them canonically.


In Theorem \ref{thm:12} (\ref{thm:12.2}), a special generic map $f:M \rightarrow {\mathbb{R}}^2$ may not be realized as a round fold map, up to $\mathcal{QA}$-equivalence. This map may not be realized as an image simple fold map into ${\mathbb{R}}^2$, up to $\mathcal{QA}$-equivalence.
\end{Rem}
\section{Conflict of interest. Data availability. AI.}
The author is a researcher at Osaka Central Advanced Mathematical Institute (OCAMI researcher). This is funded by MEXT Promotion of Distinctive Joint Research Center Program JPMXP0723833165. He thanks all there for their hospitality: he is not employed by this or any related project. 
 
We have no data other than the present file, for the present paper. We do not assume non-trivial mathematical arguments from formally unpublished preprints. It is no problem we refer to them, to some extent.

Essentially, AI is not used for our mathematical arguments.

\end{document}